\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,booktabs}
\usepackage[a4paper,textwidth=147mm,textheight=232mm,centering]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[hyphens]{url}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The Topology of Circular Colourings of Quadratic Spaces},
  pdfauthor={Hugo Sun},
  pdfsubject={Combinatorics, topology and valuation theory},
  pdfkeywords={Circular colouring, winding number, quadratic form, valuation space, universality}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}

\newcommand{\eps}{\varepsilon}
\newcommand{\cc}{\chi_{\mathrm c}}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\chr}{\operatorname{char}}
\newcommand{\sg}{\{\pm1\}}
\newcommand{\ang}[1]{\langle #1\rangle}
\title[Topology of circular colourings]{The Topology of Circular Colourings\\ of Quadratic Spaces}
\author[Hugo Sun]{Hugo Sun\\\NoCaseChange{\textit{Independent researcher}}}
\thanks{Email: \href{mailto:maths@hugosun.com}{\texttt{maths@hugosun.com}}\qquad
ORCID: \href{https://orcid.org/0009-0003-6242-4474}{\texttt{0009-0003-6242-4474}}}
\date{}
\DeclareMicrotypeSet[expansion]{body}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{body}
\begin{document}
\begin{abstract}
We study normalized circular colourings below three on a component
of a nonbipartite unit-distance graph of a quadratic form, with
the topology of pointwise convergence. Using the arithmetic
classification of the companion paper, we show that windings
classify the connected components of this space. At the minimum
parameter of a winding the corresponding colourings form a polytope
whose dimension is determined by repeated primes. The full space
strongly deformation retracts onto a copy of the winding space.
For each prime $p\ge5$ every nonempty compact metrizable
zero-dimensional space occurs as the space of optimal maps up to
circle isometry on a component at $2p/(p-1)$. Positive binary forms
over totally real algebraic fields suffice. Every continuous map
between such spaces occurs by restriction under scalar extension.
For global fields and for function fields of arithmetic surfaces
or surfaces over finite fields, we classify the possibilities by
rank. In the surface cases of rank at least two we describe the
isolated optimal maps by flags. In finite rank at least four we
parametrize the remaining maps by orders on monomials at crossings
on a resolved surface.
\end{abstract}
\maketitle
% intro.tex
\section{Three spaces of colourings}

For a nonbipartite unit-distance graph of a quadratic form, every
optimal circular colouring below three is additive on each component
up to translation
\cite[Theorem 1]{Core}. This rigidity is compatible with considerable
freedom. For instance, for $x^2+11y^2$ on the rational plane there
is a single optimal map up to circle isometry on each component. Passing
to $\Q(\sqrt5)$ gives two choices. Both optima are $11/5$. At
$11/4$ over the latter field there are sixteen connected components
of normalized colourings, eight of them ten-dimensional polytopes.
Over a suitable algebraic extension the optimal maps modulo
circle isometry form a Cantor set.

We describe the space of maps with one winding, the space of
windings and the space of optimal maps up to isometry. The last
space can be prescribed, along with its restriction maps. On
finitely generated fields of small transcendence degree its
isolated points have a geometric description.

\subsection{The arithmetic input}
Let $q$ be a quadratic form on a vector space $V$ over a field $K$
of characteristic different from two. Write $B$ for the symmetric
bilinear form with $B(x,x)=q(x)$. In the graph $G(q)$ two
vertices are adjacent when their difference is a step, that is, an
element of $U=\{u:q(u)=1\}$. Work on the component $A=\ang{U}_\Z$
of zero. We assume $G(q)$ nonbipartite unless specified otherwise.
A circular $r$-colouring is a map from $A$ to $\T=\R/\Z$ at distance
at least $1/r$ on edges. Write $\cc(q)$ for the infimum of
admissible $r\ge2$. Normalize by $c(0)=0$ and use the topology
of pointwise convergence. The group $\mathcal G$ consists of
linear isometries differing from the identity by a finite-rank map.
It acts transitively on $U$ by reflections
$H_z x=x-2B(x,z)z/q(z)$ with $q(z)\ne0$.

We recall the two main inputs from \cite{Core}. Fix $e\in U$.
A reduction at an odd prime $p$ is a unital ring homomorphism
$\rho:S=\Z[1/2,B(u,v):u,v\in U]\to\F_p$ satisfying
\begin{equation}\label{gram}
 \rho B(u,v)=\eps(u)\eps(v),\qquad
 \eps(u)=\rho B(e,u)\in\sg .
\end{equation}
Signs in real expressions are read as ordinary integers. Changing
the normalization to $u$ multiplies the signs by $\eps(u)$.
For $X\in\mathcal G$ we have
\begin{equation}\label{char}
 \eps(Xu)=\eps(Xe)\eps(u),
\end{equation}
by invariance of $B$. Each sign sum on an odd closed walk is odd
and divisible by $p$, so the possible primes are bounded.

\begin{thm}[Arithmetic classification {\cite[Theorem 1]{Core}}]\label{main}
Outside the case where the quotient by the radical is $xy$ over
$\F_5$, the following are equivalent.
\begin{enumerate}
\item $\cc(q)<3$.
\item A reduction exists at some $p\ge5$.
\item Some valuation ring $\OO$ of $K$ of residue characteristic
$p\ge5$ satisfies
\begin{equation}\label{avoid}
 q(e^\perp)\cap\OO^\times=\varnothing .
\end{equation}
\end{enumerate}
The primes in (2) and (3) coincide. For the largest such $p$ the
optimum is $2p/(p-1)$ and the maps up to circle isometry are
$x\mapsto (p-1)\rho B(x,e)/(2p)\bmod1$, one for each reduction
at $p$, using integer lifts. In the exception take $p=5$ and
replace $\rho B(-,e)$ by the two functionals on the quotient taking
values $1,\pm1$ on $(1,1),(2,3)$.
\end{thm}

We use additive valuations $\nu$ with $\nu(0)=\infty$.
For $y\perp e$ set
\begin{equation}\label{stereo}
 u(y)=\frac{(1-q(y))e+2y}{1+q(y)}
\end{equation}
when defined. If \eqref{avoid} holds, the associated reduction
is obtained by taking residues, and $\eps(u(y))$ is positive
exactly when $\nu(q(y))>0$. We need this correspondence also at
three for fields of characteristic zero or at least five
\cite[Lemma 10]{Core}. In these characteristics any reduction
forces anisotropy modulo the radical. Indeed a split plane
represents $-1$ perpendicularly to a unit.

Put $\alpha=1-2/r$. The increment on a directed edge is $1-2t$,
where $t$ represents the colour difference in
$[(1-\alpha)/2,(1+\alpha)/2]$. For a closed walk $R$ its winding
$W(R)$, the sum of the increments, satisfies
\begin{equation}\label{wind}
 W(R)\in |R|+2\Z,\qquad |W(R)|\le |R|\alpha .
\end{equation}
We take $0\le\alpha\le1/3$. Four-step windings vanish, so swapping
adjacent steps preserves the sum. Moving one step past a closed walk
proves invariance under translation. Thus $W$ is a function on
relations, the finite lists of steps with sum zero. We restrict
to maps whose six-step windings vanish, a condition automatic
below three.

\begin{thm}[Winding decomposition {\cite[Theorem 3]{Core}}]\label{decomp}
The possible windings are exactly
\begin{equation}\label{formula}
 W(R)=\sum_i\frac{d_i}{p_i}\sum_{u\in R}\eps_i(u),
 \qquad\sum_i |d_i|/p_i\le\alpha,\qquad\sum_i d_i\text{ odd}.
\end{equation}
The integers $d_i$ have finite support and are unique. The indices
run over reductions with $p_i\ge5$, using instead the two normalized
signs at five in the exception. Each winding has an additive
realization with increments $f=\sum_i(d_i/p_i)\eps_i$.
\end{thm}

We use one further consequence of the arithmetic argument.
For any finite list of distinct reductions every sign pattern
occurs on a single step \cite[Lemma 13]{Core}. This holds for the
support of \eqref{formula}, including the single active sign in the
exceptional case.

\subsection{Results}
\begin{thm}\label{poly}
Fix a winding \eqref{formula} with support $I$, let
$I_p=\{i\in I:p_i=p\}$ and put $\beta=\sum_{i\in I}|d_i|/p_i$.
Use the topology of pointwise convergence on colourings of $A$
normalized by $c(0)=0$.
\begin{enumerate}
\item The least possible $\alpha$ is $\beta$. At this value the
colourings with the prescribed winding are parametrized, homeomorphically,
by a convex polytope of dimension
\[
 \prod_{p:I_p\ne\varnothing} p^{|I_p|-1}-1 .
\]
Exactly one of them is additive. Thus rigidity holds if and only
if the primes on the support are pairwise distinct.
\item For each $\beta\le\alpha\le1/3$ these colourings form a
contractible connected component of the space of normalized
colourings at that parameter. If $\alpha>\beta$, no two distinct
vertices have a forced colour difference.
\item For fixed $\alpha$ the contractions of all these components
can be made simultaneously. More precisely the space of normalized
colourings in Theorem~\ref{decomp} strongly deformation retracts onto
a copy of its winding space, consisting of additive maps.
The winding is determined by its values on the isometric copies
of any one odd relation.
\end{enumerate}
\end{thm}

The dimension formula comes from computing an additive subgroup of
$A$ generated by a restricted set of unit vectors. This calculation,
Proposition~\ref{quotient}, is independent of the winding theorem.
In particular every colouring at the minimum for its winding descends
to a finite product of cycles. Corollary~\ref{finiteimage} determines
the possible cardinalities of its image.

We next take the quotient topology on optimal maps modulo circle
isometry. Equivalently, after normalizing at zero, we quotient by
$c\mapsto-c$. Even for a fixed optimum with each map rigid in the
sense of Theorem~\ref{main}, these spaces can vary widely.

\begin{thm}\label{universality}
Fix a prime $p\ge5$. For countable quadratic spaces with
$\cc=2p/(p-1)$, the possible spaces of optimal colourings on $A$
modulo isometries of $\T$ are precisely the nonempty compact
metrizable zero-dimensional spaces.

More precisely, if $K$ is algebraic over $\Q$, restriction
to a $K$-subspace with the same circular chromatic number gives a
closed embedding of these spaces. Every inclusion $Y\subseteq Z$
of a nonempty closed subset of such a space is obtained this way,
up to homeomorphism. It suffices to vary a totally real algebraic
field and use the fixed pair
\[
 x^2+d y^2+cdz^2\quad\supset\quad x^2+d y^2
\]
with $d=p$ or $3p$ chosen so that $d\equiv3\pmod4$ and $c$
any positive integer for which $-c$ is a nonsquare modulo $p$.

For restriction under \emph{scalar extension}, every continuous
map $Y\to Z$ of nonempty compact metrizable zero-dimensional
spaces occurs up to homeomorphism. Use just $x^2+d y^2$ over
totally real algebraic fields $K\subseteq L$. One can fix $K$
and the identification of its space of optimal maps with $Z$
before specifying $Y$ and the continuous map.
\end{thm}

Finite generation of the field changes the answer. Write
$\mathcal C$ for the Cantor space and $F_n$ for a discrete space
of $n$ points, including $F_0=\varnothing$.

\begin{thm}\label{curves}
Fix a prime $p\ge5$. Suppose $\cc(q)=2p/(p-1)$ and
$\rank q\ge2$. As $K$ and $q$ vary in each entry of the table,
the possibilities for the optimal maps on $A$ modulo isometries
of $\T$ are exactly the spaces indicated. Here $n\ge1$, $m\ge0$,
and a dash denotes impossibility.
\[
\begin{array}{l|ccc}
 K & \rank q=2,3 & \rank q=4,5,6,7 & \rank q\ge8\\ \hline
 \text{global field} & F_n & - & - \\
 \text{one variable over a number field}
   & \mathcal C & F_n\ \text{or}\ \mathcal C\sqcup F_m & F_n\\
 \text{two variables over a finite field}
   & \mathcal C & F_n\ \text{or}\ \mathcal C\sqcup F_m & -
\end{array}
\]
The last two rows concern finitely generated extensions of the
indicated transcendence degrees. Each case occurs at every indicated
rank, including infinite rank in the second row. The first row
holds separately for number fields and global function fields.
For the other rows it suffices to take $\Q(T)\subset\R$ with
positive definite forms for any fixed positive transcendental $T$,
and $\F_p(s,t)$, respectively.
\end{thm}

In odd or zero characteristic and rank one a component is obtained
from a doubly infinite path
or a cycle by replacing each vertex by an independent set. The
stated optimum then occurs only in characteristic $p$, with a
single map up to isometry.

The rank bound in the last row persists without finite generation.
Over any field of characteristic $p\ge5$ and finite transcendence
degree $t$, a reduction forces $\rank q\le 2^{t+1}-1$.
Theorem~\ref{degree} sharpens this bound in terms of the value
group and gives a mixed-characteristic version.

Passing from $\Q$ to $\Q(T)$ can change the space
of optimal colourings from a single point to a Cantor space while
preserving the optimum. Adding two coordinates can restore
uniqueness. Section~\ref{surface} proves the surface rows by
locating the isolated points at crossings of divisors on regular
surfaces. In finite rank at least four the remaining reductions
are parametrized explicitly by orders of monomials at the good
crossings (Proposition~\ref{slopes}). Only Section~\ref{surface}
uses resolution of surfaces and the Hasse--Minkowski theorem.

\subsection{Related work}
Winding invariants for finite circular colouring problems appear
in Brewster et al.\ \cite[Theorem 5]{BMMN} and Brewster and Moore
\cite{BrewsterMoore}. Gal\'an \cite{GalanW,GalanF} uses characters
and permutations of tight steps on abelian Cayley graphs.
The \texttt{kooshi} project \cite[T21--T24]{KooshiF} studies the
polytope of lifts of a winding to slopes on generators in a lattice
Cayley graph. Here we parametrize all normalized maps of one winding,
which can vary even when there is only one additive map. Related
topological questions for discrete targets concern graph Hom
complexes. See Fujii et al.\ \cite{Fujii} for cycle targets and
Dochtermann \cite{Dochtermann} for universality up to homotopy.
Our universality results concern homeomorphisms of spaces of
actual optimal maps to the circle. The arithmetic construction
uses quadratic towers of the kind studied by Rago and Spirito
\cite{RagoSpirito}.

% fibres.tex
\section{Colourings with prescribed winding}\label{fibres}

Fix a winding in Theorem~\ref{decomp}, and use the notation of
Theorem~\ref{poly}. On changing the base unit to a step on which
$f(u)=\sum_i(d_i/p_i)\eps_i(u)$ attains $\beta$, we can and do take
$d_i>0$ on the support. Indeed all maximizing signs occur together
by sign separation, and changing the base unit multiplies
each original sign function by its value there. The exceptional case
has only one term and follows from Theorem~\ref{main} at the minimum.
The simultaneous test and the subgroup computation below use
actual reductions. We return to the exceptional case in the
proof of Theorem~\ref{poly}.

\subsection{Simultaneous equality}
Call a step \emph{extremal} if $|f(u)|=\beta$, i.e.\ all its signs
agree. Write $A_0$ for the additive subgroup generated by these steps.

\begin{lem}\label{common}
For any nonempty finite family of reductions at primes at least five
on a nonbipartite space, there is a relation beginning with $e$
all of whose signs at all these reductions are positive.
\end{lem}
\begin{proof}
In positive characteristic repeat $e$ as often as the characteristic.
In characteristic zero choose an inducing valuation for each reduction.
At place $i$ call $a\in K$ moderate if
$\nu_i(a)\le\nu_i(m)$ for some nonzero integer $m$.
The nonmoderate elements form a $\Q$-subspace. Indeed multiplying
by a nonzero integer preserves nonmoderateness in both directions,
by comparing with all nonzero integer multiples of that integer.

Write the steps of one odd relation as $r_j e+z_j$, $z_j\perp e$.
At each place some $q(z_j)$ is moderate. Indeed the sum of the
$r_j$ is zero while the sum of their residue signs is an odd
integer. At least one difference $r_j-\eps_i(r_j e+z_j)$ is
therefore moderate. Multiplying by the unit $-r_j-\eps_i(r_j e+z_j)$
gives $q(z_j)$. At every
place all $B(z_j,z_k)$ reduce to zero by \eqref{gram}.
There is an integral combination $y$ of the $z_j$ for which $q(y)$
is moderate at \emph{all} places. Indeed start with $y=0$ and add
one place at a time. At the new place pick a suitable $z_j$ and
replace $y$ by $y+n z_j$. At each old place the constant term of
$q(y+n z_j)$ is moderate and at the new one the leading coefficient
is moderate. Three bad integers $n$ at a place would put all coefficients
in its nonmoderate subspace by quadratic interpolation over $\Q$.
Thus finitely many integers are excluded.

Choose a positive integer $L$ divisible by a witnessing integer at
each place. Then $\nu_i(L)\ge\nu_i(q(y))>0$ at every place,
so $\nu_i(q(y/L))<0$. Put $u=u(y/L)$, $w=u(-y)$
and $z=H_{u-w}e$. Here $q(u-w)\ne0$ by anisotropy modulo the
radical, since the two signs are opposite. Expanding \eqref{stereo}
as in \cite[Lemma 11]{Core} gives
\[
 (L+1)(e-z)=(L-1)(u-w).
\]
The trace of this identity gives $\eps_i(z)=-1$ at every place
since $L\equiv0\bmod p_i$. Thus the steps $e,-z,-u,w$ with
the displayed multiplicities give the required relation.
\end{proof}

Normalize at any given extremal step and apply Lemma~\ref{common}.
In the original normalization $f$ is constant on the resulting walk,
so equality in \eqref{wind} forces the increment on that step at
every vertex when $\alpha=\beta$.

\subsection{The subgroup generated by the extremal steps}
The following computation of $A_0$ is independent of the coefficients.
All spans here are over $\Z$. We may work modulo the radical,
since every radical vector is a difference of two lifts of $e$,
both extremal.

\begin{prop}\label{quotient}
For any nonempty finite family of distinct reductions at primes
$p_i\ge5$ on a nonbipartite space, normalize the signs at $e$ and
let $A_0$ be generated by steps on which they all agree.
The residue maps induce an isomorphism
\begin{equation}\label{quot}
 A/A_0\ \xrightarrow{\ \sim\ }\ D
 =\prod_p\left(\F_p^{I_p}/\F_p\mathbf1\right),
 \qquad I_p=\{i:p_i=p\},
\end{equation}
where the product uses the primes in the family.
\end{prop}

\begin{proof}
Surjectivity follows by subtracting $e$ from a step with a single
negative sign. To prove injectivity we first pass from vectors to
scalars and then show that the scalar obstruction is detected in
prime fields.

\smallskip\noindent\emph{Spans by sign pattern.}
Give each step the grade of its sign vector in $\sg^I/\sg$,
where we divide by simultaneous negation and write the group law
additively. For each grade $s$ let $A_s$ be the span of its steps
and $T_s$ the span of their doubled traces $t_u=2B(e,u)$, including
also $1$ among the generators of $T_0$. By \eqref{char}, $2B(u,v)$
is a doubled trace whose grade is the sum of the two grades. We have
\[
 T_s T_b\subseteq T_{s+b},\qquad T_s A_b\subseteq A_{s+b},
\]
as follows from
$t_ut_v=2B(u,v)-2B(H_e u,v)$ and $t_u Xe=X(u-H_e u)$.
Thus $T=\sum_s T_s$ and $T_0$ are rings. No direct sum is asserted.
Write
\[
 I_s'=T_0\cap T_s,\qquad J=\bigcap_s T_s.
\]
Then $I_s'$ is an ideal of $T_0$, also preserved by $T_s$, and
$J$ is an ideal of $T$ with $JA\subseteq A_0$.

\smallskip\noindent\emph{A reflection calculation.}
Take a step $u$ of grade $s$ and any step $w$. Put $h=2B(u,w)$.
For $c\in\{2,3,7,-7,-2\}$ the negative of the reflection in $w+cu$
sends $u,w$ to $v,Y$ given by
\begin{equation}\label{switch}
 D_c=1+ch+c^2,\qquad
 D_c v=(c^2-1)u+(2c+h)w,\qquad Y=w+c(u-v).
\end{equation}
Indeed $D_c$ reduces to $(1+c\eps_i(u)\eps_i(w))^2$, nonzero since
$c\ne\pm1\bmod p_i$. Taking traces in \eqref{switch} shows that
$v,Y$ have the signs of $u,w$, respectively.

If $w$ has grade zero, then $c(u-v)=Y-w$ lies in $A_0\cap A_s$,
which is preserved by $h\in T_s$. As
$D_c(u-v)=2u-hw+c(hu-2w)$ and $hu\in A_0$, multiplying by
$c$ gives $c(2u-hw)\in A_0$.
Using $c=2,3$ gives
\begin{equation}\label{spanid}
 2u-hw\in A_0,\qquad 2t_u-h t_w\in I_s'.
\end{equation}
For $w=e$ we also have $t_Y-2=c(t_u-t_v)\in I_s'$. Hence
\[
 c^2(t_u^2-4)=D_c(t_Y-2)\in I_s',
 \qquad t_u^2-4\in I_s'
\]
again by $c=2,3$. For $w$ of grade zero, $h$ itself is a doubled
trace of grade $s$, so $h^2-4\in I_s'$ as well. Multiplying the
second expression in \eqref{spanid} by $2t_u+h t_w\in T_s$ gives
$4t_u^2-h^2t_w^2\in I_s'$, hence $4(t_w^2-4)\in I_s'$.
For arbitrary $w$ the step $H_w e$ has grade zero and doubled trace
$2-t_w^2$. Applying the last inclusion to this step gives
\begin{equation}\label{zeroor}
 4t_w^2(t_w^2-4)\in I_s'.
\end{equation}

\smallskip\noindent\emph{Removing the extra factors.}
We claim that $2$ and all $t_w^2$ are units modulo $I_s'$ in $T_0$.
Take a maximal ideal containing $I_s'$ and dominate the corresponding
local ring by a valuation ring. Every doubled pairing is integral there
since its square belongs to $T_0$. Fix $u$ of grade $s$, which exists
by separation. In the residue field $t_u^2=t_v^2=4$ in \eqref{switch}.

Suppose first that the residue characteristic is two. Choose
$\delta=\pm1$ with $\nu(2+\delta h)\le\nu(4)$, possible by addition.
At $c=\delta$ the formula gives $v=\delta w$. On changing $c$ to
$-7\delta$, both $D_c$ and the numerator of $t_v$ change by multiples
of $8$ in the valuation ring. Thus $D_c$ retains its value and
$t_v-\delta t_w\in2\OO$. Since $t_v$ vanishes in the residue field,
so does every $t_w$. By transitivity this holds for all doubled
pairings. Expanding $q$ on an odd relation gives $0=1$ in the residue
field, a contradiction.

Otherwise, by \eqref{zeroor}, both $t_w$ and $h$ reduce to elements
of $\{0,\pm2\}$. If $t_w$ reduces to zero, choose $c=\pm2$ so
$D_c$ reduces to $1$ or $5$. But $D_c t_v=3t_u$ in the residue
field would give $D_c^2=9$, impossible since $9-1$ and $25-9$
are powers of two. This proves the claim.

It follows that $t_w^2-4\in J$ for every step, and $2$ is a unit in
$T_0/J$ since a maximal ideal containing $J$ contains some $I_s'$.
Now $2B(e,-)$ induces an additive isomorphism $A/A_0\to T/T_0$.
It is surjective by construction. For injectivity use
$2x-2B(e,x)e\in A_0$ by \eqref{spanid} with $w=e$, and invertibility
of two on $A/A_0$ since $JA\subseteq A_0$.

\smallskip\noindent\emph{Descent to prime fields.}
Put $C=T/J$, $C_0=T_0/J$. In every prime quotient of $C$ the
$t_w$ become $\pm2$. The trace of an odd relation excludes
characteristic zero, so the quotient is a prime field of odd
characteristic $p$. As $S=T[1/2]$, the reflection identity in
\cite[Lemma 10]{Core} gives a reduction, allowing also $p=3$.
In fact the \emph{localization} at this prime is the same field.
Each $t_w$ is exactly $2$ or $-2$ in the local ring, since their
difference $4$ is a unit. The $2p$-step positive test for this
reduction \cite[Lemma 11 and the preceding paragraph]{Core}
gives $4p=0$ there by taking doubled traces. Thus $p=0$
in the local ring, as asserted.

Two distinct primes of $C$ with the same contraction to $C_0$ give
two of the selected reductions at a common prime. Otherwise, by
sign separation, a step with negative sign at one unselected
reduction and positive signs at the other and at all selected
reductions has grade zero. Its doubled trace distinguishes the
restrictions.

Let $a\in T$ have agreeing residues at the selected reductions
above each common prime. Its class in $C$, still denoted $a$, therefore
has equal residues at primes with the same contraction. If $a\notin C_0$,
choose a maximal ideal $\mathfrak n$ of $C_0$ containing
$\{r\in C_0:ra\in C_0\}$. Choose an integer $n$ representing $a$
at all primes above $\mathfrak n$, or zero if there are none.
The annihilator of $a-n$ in $C$ is disjoint from
$C_0\setminus\mathfrak n$, so is contained in a prime disjoint from
this set, by localization. That prime contracts to $\mathfrak n$,
since the contraction has prime field quotient. But $a-n$ vanishes
in the corresponding local ring, so an element outside the prime
annihilates it, a contradiction. Hence the original $a$ belongs to
$T_0$. Applying this to $2B(e,x)$ proves injectivity in \eqref{quot}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{poly}, parts (1) and (2)]
Choose the additive realization $c_0$ with increments $f$.
For any other
colouring $c$ with the same winding and $c(0)=0$, the differences
between its real edge representatives and those of $c_0$ sum to zero
on every closed walk. Integrate these differences from zero to obtain
a unique $h:A\to\R$ with $h(0)=0$. Then
\[
 c=c_0+h\pmod1,\qquad
 \abs{f(u)-2(h(x+u)-h(x))}\le\alpha .
\]
Conversely these inequalities suffice. The correspondence is continuous
in both directions for pointwise convergence, since the edge
representatives vary continuously and each integration uses a finite
path. If $c$ is additive the differences along each step are constant,
hence $h$ is additive.

At $\alpha=\beta$ the simultaneous equality argument makes $h$
constant on cosets of $A_0$. Thus $h$ is a function on $D$ by
Proposition~\ref{quotient}, and the only additive possibility is zero.
In the exceptional case $A_0=A$, $D=0$ and $h=0$ at the minimum
by Theorem~\ref{main}.
Write $g_i$ for the image of $-2$ times the $i$th coordinate vector
in $D$. The polytope has the particularly simple description
\begin{equation}\label{polyineq}
 h(0)=0,\qquad h(z)-h(z+g_i)\le d_i/p_i\qquad(z\in D,\ i\in I).
\end{equation}
Indeed use steps with just one negative sign. Conversely a step with
negative set $L$ maps to $\sum_{i\in L}g_i$. Summing the inequalities
for $L$ and for its complement gives both bounds, since $\sum_i g_i=0$.
The polytope is bounded because the $g_i$ generate the finite group,
and zero satisfies all inequalities strictly. Its dimension is
therefore $|D|-1$. When $\alpha>\beta$ arbitrary sufficiently small
bounded functions on $A$ with $h(0)=0$ work. Finally winding is
constant on connected sets by \eqref{wind}, and the displayed
constraints on potentials are convex.
\end{proof}

\begin{cor}\label{finiteimage}
For a prescribed winding at its minimum let
$L=\prod_{p:I_p\ne\varnothing}p$. Every colouring of $A$ with that
winding factors through the same finite quotient
\[
 A\longrightarrow P=\prod_{i\in I}\F_{p_i}
\]
with each step mapping to a vector of signs. Two vertices have the
same colour in every such colouring exactly when their images in
$P$ coincide. The possible numbers of colours used are precisely
\[
 L,2L,\ldots, |D|L=|P|.
\]
A potential $h$ is a vertex of \eqref{polyineq} exactly when the
edges of equality, viewed as undirected edges on $D$, connect $D$.
Every such vertex uses $L$ colours.
\end{cor}
\begin{proof}
Keep the positive normalization. Use the coordinate maps
$x\mapsto\rho_i B(x,e)$, or the specified functional in the
exceptional case. Its target graph is the categorical
product of the cycles $C_{p_i}$, with adjacency in every coordinate.
All sign patterns occur. Differences of steps therefore give twice
each coordinate vector, proving surjectivity. The diagonal subgroup $\Delta$
generated by the image of $e$ has order $L$, with $P/\Delta=D$.

The additive centre $c_0$ factors through $P$. Indeed add the
coordinate maps with multipliers $d_i(p_i-1)/(2p_i)$ modulo one.
On a step the result agrees with $(1-f(u))/2$ modulo one, since
$\sum_i d_i\eps_i(u)$ is odd.
It maps $\Delta$ bijectively onto $H=L^{-1}\Z/\Z$. Indeed $c_0(e)=(1-\beta)/2$ has exact denominator $L$.
For each $p$ the sum of the $d_i$ over $I_p$ is strictly between
zero and $p$, so $L\beta$ is prime to $L$, and $L\beta$ is odd.
Thus $c_0+h$ takes the colours $h(z)+H$ on the preimage of each
$z\in D$. The values of $h$ away from zero may be chosen independently
in a small open interval about zero. This proves the assertion
about pairs and gives every indicated number of colours.

If the equality edges fail to connect $D$, add a small constant on
one component missing zero. Either sign is possible by finiteness,
so $h$ is not extreme. Conversely, in any convex decomposition of $h$
both summands must preserve all its equalities. On a connected graph
these and the normalization determine $h$. All its coordinates
then lie in $L^{-1}\Z$, giving just $L$ colours.

There is also an explicit way to write any minimizer, in potential
coordinates, as an average of ones using $L$ colours.
Indeed \eqref{polyineq} is preserved on replacing $h$ by
$z\mapsto\lfloor Lh(z)+t\rfloor/L$ for $0\le t<1$, since each
bound is in $L^{-1}\Z$. The average over $t$ is $h$ and only
finitely many functions occur.
\end{proof}

\subsection{Recovering a winding from one odd relation}

\begin{proof}[Proof of Theorem~\ref{poly}, part (3)]
Equip windings with the topology of pointwise convergence on relations.
This is a compact zero-dimensional space. Indeed the colouring space
is closed in $\T^A$, the edge representatives vary continuously on
the allowed arc, and \eqref{wind} puts each winding coordinate in
a finite set.

For each winding choose the additive colouring $c_0$ with increments
$f$ given by \eqref{formula}. We need continuity of this choice
as the winding varies. Fix an odd relation $R=(u_1,\ldots,u_k)$.
Outside the exceptional case, choose $Y_j\in\mathcal G$ with
$Y_j e=u_j$. For functions on $\mathcal G$ let
\[
 (TF)(X)=\sum_{j=1}^k F(XY_j).
\]
For $F(X)=f(Xe)$ this is $W(XR)$. By \eqref{char}, $F$ is a finite
linear combination of eigenfunctions of $T$ with eigenvalues
$\sum_j\eps_i(u_j)$, all odd integers in $[-k,k]$.
Let $P$ be the polynomial defined by
\[
 1-tP(t)=\prod_{\substack{-k\le m\le k\\m\ {\rm odd}}}(1-t/m).
\]
Then
\[
 F=P(T)\bigl(X\mapsto W(XR)\bigr).
\]
Thus every increment is a fixed linear combination of finitely many
of these windings. This works uniformly in the choice and number of
reductions.

In the exceptional case $f$ is one of four signed functionals
on the sphere divided by five, read with values $\pm1/5$.
Swapping the two unit basis vectors in Theorem~\ref{main} preserves
the first normalized sign and negates the second. The swap lifts to
an isometry fixing the radical. Since $W(R)$ is odd, its value and
the value on the swapped relation distinguish all four possibilities.

In either case the orbit data determine $f$, hence the entire winding,
and $c_0$ varies continuously by integration along finite paths.
Likewise the potential $h$ defined in the proof of part (1) varies
continuously with the colouring. The homotopy
$c_0+(1-t)h\bmod 1$ for $0\le t\le1$ preserves each winding by
convexity and fixes every chosen $c_0$. The winding map on the image
of the retraction is the continuous inverse of the choice just made.
\end{proof}

\subsection{The topology in terms of reductions}
For a nonbipartite space in characteristic different from two let
$X_p$ be the space of reductions at $p\ge5$ in the product
$\F_p^S$, with $\F_p$ discrete. It is compact and zero-dimensional,
since the defining equations are closed. Only finitely many $X_p$
are nonempty by the odd-walk bound. In the exceptional case take
$X_5$ to be the two normalized signs, with the discrete topology,
and all other $X_p$ empty.

\begin{cor}\label{configuration}
At each $0\le\alpha\le1/3$ the winding space in Theorem~\ref{decomp}
is homeomorphic to the following quotient. Take the disjoint union of
\[
 \prod_{j=1}^m(\sg\times X_{p_j})
 \qquad\Bigl(m\ \text{odd},\quad \sum_{j=1}^m 1/p_j\le\alpha\Bigr)
\]
over lists of primes with $X_{p_j}\ne\varnothing$.
Identify lists by permutation and cancellation of opposite copies of
the same point. In particular, at the optimum below three with largest
prime $p$, the space of optimal maps on $A$ modulo circle isometry
is homeomorphic to $X_p$.
\end{cor}
\begin{proof}
There are only finitely many products. Give a point of $X_p$
one term of coefficient $+1$ or $-1$ for each occurrence.
Formula~\eqref{formula} gives a continuous surjection onto the winding
space with precisely the stated identifications, by uniqueness.
A continuous surjection from a compact space onto a Hausdorff space
is a quotient map. At the optimum only one letter is possible.
Normalize at zero and take the orientation in which
$c(e)=(p-1)/(2p)$. This is a continuous choice of representative
since the two possibilities for the difference $c(e)-c(0)$ are
distinct. The claim follows from Theorems~\ref{main} and~\ref{poly}.
\end{proof}

% places.tex
\section{Recovering a valuation from a colouring}\label{places}

\subsection{The valuation determined by the signs}

A colouring can come from many valuations. The ambiguity has a
simple description. Keep the nonbipartiteness assumption, and let
$\rho$ be a reduction at a prime $p\ge5$.

\begin{thm}\label{canonical}
There is a unique coarsest valuation ring $\OO_\rho$ inducing $\rho$.
The inducing rings are precisely its refinements, that is, the
valuation rings contained in $\OO_\rho$. Moreover
\begin{align}
 \OO_\rho&=\{a\in K:\ \eps(u(y))=1\implies\eps(u(ay))=1
                     \text{ for every }y\perp e\},\label{cone}\\
 S_{\ker\rho}&=\{a\in\OO_\rho:\bar a\in\F_p\}\label{pvd}
\end{align}
where the bar denotes residue in $\OO_\rho$.
In particular the two rings have the same maximal ideal.
\end{thm}
\begin{proof}
Fix an inducing ring with value $\nu$ as in \cite[Lemma 10]{Core}.
By \eqref{avoid}, \eqref{stereo} is defined for every $y\perp e$.
The right side of \eqref{cone} contains the chosen ring, is closed
under products, and with any $a$ contains all elements of value
at least $\nu(a)$. This last property gives closure under
addition by the valuation inequality, so it is a valuation ring. Write $w$ for its
valuation.

For every nonzero transverse value $d=q(y)$, the inverse $1/d$
is also transverse, by using $y/d$. If $\nu(d)>0$, multiplication
by $1/d$ fails the test in \eqref{cone} at $y$. Thus $w(d)>0$.
Applying this to $1/d$ deals with the other sign. It follows that
$w$ satisfies \eqref{avoid}, and all traces reduce to the same
signs. Indeed a step $xe+z$ with $z\perp e$ and $x\ne-1$ is
$u(z/(1+x))$. The new residue characteristic must be $p$, since
the only alternative is zero and summing traces on an odd relation
would give a zero sum of an odd number of signs.

This proves that $\OO_\rho$ induces $\rho$ and contains every
inducing ring. In any refinement the strict signs of the values
$w(d)$ persist, as does positivity on $p$. This proves the first
assertion.

The inclusion from left to right in \eqref{pvd} is immediate. Let
$\m$ be the maximal ideal of $\OO_\rho$. Every $d=q(y)\in\m$ with
$y\perp e$ belongs to $S_{\ker\rho}$, since
$d=(1-r)/(1+r)$ with $r=B(e,u(y))$ reducing to one.
Now take any $0\ne a\in\m$. Since $a^{-1}$ fails \eqref{cone},
there is a $y\perp e$ with $w(d)>0>w(d/a^2)$ for $d=q(y)$.
The three values
\[
 q(y)=d,\qquad q((a/d)y)=a^2/d,\qquad
 q((1+a/d)y)=d+2a+a^2/d
\]
all belong to $\m$. Subtraction and division by two give
$a\in S_{\ker\rho}$. Adding integers proves \eqref{pvd}.
\end{proof}

In rank at least two, $\m\ne0$ since there is a nonzero transverse
value. For $0\ne b\in\m$ we have $b\OO_\rho\subseteq\m$, so
$S_{\ker\rho}$ has fraction field $K$. It is a \emph{pseudo-valuation
domain} in the sense of Hedstrom and Houston
\cite[Theorem 2.7]{HH}. In rank one the nonbipartite case here has
$K$ of characteristic $p$, $\OO_\rho=K$ and $S=\F_p$.

\subsection{Connected components}
Here is a second description, using only valuation rings. In
the following statement we exclude the exceptional split plane.
Give the set $\mathcal V_p$ of valuation rings in
Theorem~\ref{main}(3) the Zariski topology generated by the
conditions $a\in\OO$ for $a\in K$. The constructible topology
allows also the complementary conditions. The distinction matters
for connectedness.

\begin{cor}\label{components}
The space $X_p$ is naturally homeomorphic to the space of connected
components of $\mathcal V_p$ in the Zariski topology. Each component
is irreducible with generic point $\OO_\rho$.
\end{cor}
\begin{proof}
The constructible space is compact since the valuation ring
axioms, residue characteristic and \eqref{avoid} are closed
conditions in $\{0,1\}^K$. Hence the Zariski space is also compact.
The map to $X_p$ is continuous even in the Zariski topology.
Indeed, for each nonzero transverse value $d$ the two complementary
conditions $d\in\OO$ and $1/d\in\OO$ are open. These tests determine
the signs via \eqref{stereo}, and hence the reduction by \eqref{gram}.
Thus we have a quotient map. Its fibres are closures of singletons
by Theorem~\ref{canonical}, since the closure of a valuation ring
consists of its refinements. They are therefore irreducible, and
connected subsets cannot meet two fibres since $X_p$ is totally
disconnected.
\end{proof}

For general connectedness results on spaces of valuations
dominating a local ring, see Heinzer et al.\ \cite{HLOT}. Here
the generic point follows directly from the transverse test.

% extensions.tex
\section{Examples and restriction maps}\label{examples}

\subsection{Arithmetic over number fields}
We recall two facts from \cite[Section 6]{Core}.
For squarefree $d>0$ with $d\equiv3\pmod4$ and $d>3$, over $\Q$
\begin{equation}\label{rational}
 \cc(x^2+d y^2)=2p/(p-1),
 \qquad p\text{ the largest prime divisor of }d.
\end{equation}
Over a number field every valuation ring above $p$ is the
localization at a prime above $p$. Write $q=X^2+\sum_j d_j Y_j^2$
in orthogonal coordinates modulo the radical. At each such prime,
normalize the value group to $\Z$, choose a uniformizer $\varpi$
and rescale the coordinates so that $\nu(d_j)\in\{0,1\}$. For
$p\ge5$ the prime is \emph{marked}, meaning that \eqref{avoid}
holds, precisely when
\begin{equation}\label{oddtest}
 \nu(d_j)=1\text{ for every }j,\qquad
 \sum_j\overline{(d_j/\varpi)}Y_j^2
       \text{ is anisotropic over the residue field}.
\end{equation}
Consequently a nonbipartite example below three over a number
field has rank at most three. Indeed a ternary form over a finite
field of odd order is isotropic. In the nonsingular diagonal case,
fix the third coordinate to one and intersect two translates of
scaled square sets, each containing more than half the field.
Different marked primes induce different reductions by
Theorem~\ref{canonical} and incomparability. For the optimum take
the largest underlying prime $p\ge5$.

\subsection{Sixteen components over a quadratic field}
Consider $x^2+11y^2$ over $\Q(\sqrt5)$. Its rational subgraph
is nonbipartite. The two primes over $11$ are unramified, as one
sees from $T^2-T-1\equiv(T-4)(T-8)\bmod 11$ for the integral
generator $(1+\sqrt5)/2$. These are precisely the marked primes.
The optimum is $11/5$ with two choices up to circle isometry.

At $r=11/4$, hence $\alpha=3/11$, Theorems~\ref{decomp} and
\ref{poly} give sixteen connected components of normalized colourings,
indexed by $(d_1,d_2)\in\Z^2$ with $|d_1|+|d_2|=1$ or $3$.
Four have slack. Four, with a single coefficient of modulus three,
are points. For each of the remaining eight the positive weights
are $1/11,2/11$ after indexing the smaller first. Write $g=g_1=-g_2$ in
$D\simeq\F_{11}$. The coordinates $a_z=11(h(z)-h(z+g))$ identify
the component with the ten-dimensional section
\[
 \bigl\{a\in[-2,1]^{11}:\ \textstyle\sum_z a_z=0\bigr\}.
\]
Indeed the zero sum is the sole condition for recovering a normalized
potential around the cycle. By the equality-edge test a point is a
vertex exactly when at most one coordinate lies strictly between the
bounds. Thus the vertices are the $1320$
permutations of seven ones, three copies of $-2$ and one $-1$.
Each gives an eleven-colour map, whereas the whole component
realizes all positive multiples of eleven up to $121$.

For comparison the three reductions at $7,11,13$ for
$d=3\cdot7\cdot11\cdot13$ over $\Q$, with coefficients one, give
a winding with $\beta=1/7+1/11+1/13<1/3$. Its minimum forces the
colouring up to rotation, by Theorem~\ref{poly}.

\subsection{Prescribing the space of optimal colourings}

\begin{proof}[Proof of Theorem~\ref{universality}]
The Gram ring of a countable space is countable, so the necessity
follows from Corollary~\ref{configuration}. Over an algebraic
extension of $\Q$, two comparable valuation rings of residue
characteristic $p$ coincide. Indeed their restrictions to each
number subfield coincide by the discrete valuation description above.
Thus Theorem~\ref{canonical} identifies each reduction with a
unique valuation. Taking the base unit in the smaller space,
restriction of optimal maps restricts the reduction and preserves
this valuation. It follows that the restriction map is injective.
It is a closed embedding by continuity and compactness.

We give a simultaneous construction. For a nonempty finite set $E$
of primes at least five, prescribe a pair $Y_p\subseteq Z_p$ as in
the theorem for each $p\in E$. Take
\[
 d=\prod_{p\in E}p\quad\text{or}\quad 3\prod_{p\in E}p
 \qquad\text{so that }d\equiv3\pmod4,
\]
and take $c>0$ integral with $-c$ nonsquare modulo every $p\in E$.
We will realize the inclusions by restriction of reductions at $p$
for the displayed forms. Their rational binary subgraph is
nonbipartite by \eqref{rational}. Restriction to it also excludes
reductions at any other primes at least five.

Embed $Z_p$ as a closed subset of $\{0,1\}^{\mathbb N}$ by membership
in a countable clopen base. Its finite initial strings form a tree
with one or two successors at each vertex. Our construction uses
quadratic steps in a ramification tree, cf.\ Rago and Spirito
\cite[Propositions 3.5 and 7.3 in the preprint]{RagoSpirito}.
Over each $p$ we must control two conditions. At a finite stage
a prime is marked for the binary form exactly when its ramification
index is odd, by \eqref{oddtest}. To be marked for the ternary
form we need in addition that $-c$ remain nonsquare in the residue
field. Both failures persist under extension.

Here are the available operations in a totally real number field
$L$. In $L(\sqrt a)$ we can independently prescribe splitting,
inertia or ramification at any finite list of odd primes of $L$.
Choose $a$ integral by the Chinese remainder theorem with residue
$1$, nonsquare residue, or valuation one, respectively. Prescribe
also a nonsquare at an auxiliary odd prime. Adding a sufficiently
large positive integer divisible by high powers of all underlying
primes makes $a$ totally positive. At a unit the factorization of
$T^2-a$ gives the asserted behaviour, since the trace determinant
$4a$ is a unit and the basis $1,\sqrt a$ is locally integral and
maximal. At valuation one the square root forces ramification.
Under inertia every residue from the old field becomes a square.

Starting over $\Q$, label the prime $p$ by the empty string.
For each length $n$ use two quadratic steps, simultaneously for
all $p\in E$.
\begin{enumerate}
\item Split every labelled prime. Assign its successors in the
tree of $Z_p$ to distinct children. Ramify every unlabelled prime
over $E$.
\item For each newly assigned string, split its prime if the
string is a prefix in $Y_p$, and use inertia otherwise. Retain
the label on just one child. Ramify all unassigned primes over $E$.
\end{enumerate}
Thus every labelled prime stays unramified. Any infinite path
of binary marked primes must follow labels since a prime left
over at either step ramifies at the next step. Such paths correspond
exactly to $Z_p$. Along one of them the ternary condition persists
precisely when every prefix occurs in $Y_p$, equivalently when the
point belongs to $Y_p$ by closedness.

Take the union of the fields. For either form the Gram ring
is the union of the finite-stage Gram rings. The bijections of
marked primes with reductions commute with restriction, since
residue signs restrict. Hence reductions of the union are exactly
the paths of marked primes. This bijection from the prescribed
space is continuous since every Gram element occurs at a finite
stage. Compactness makes it a homeomorphism. The two bijections
intertwine restriction with $Y_p\hookrightarrow Z_p$. Taking
$E=\{p\}$ and applying Corollary~\ref{configuration} proves the
assertion about subspaces.

\medskip
\noindent\emph{Scalar extension.}
Continue with the same $p,d$ and the binary form alone. Over
any algebraic extension of $\Q$, its admissible valuations above
$p$ are exactly those with $\nu(p)\notin 2\Gamma$, where
$\Gamma=\nu(K^*)$ for the field in question. Indeed $\nu(d)=\nu(p)$.
By Corollary~\ref{components} and incomparability this constructible
space is homeomorphic to $X_p$. Restriction along field inclusions
preserves admissibility and restricts the signs, hence induces
restriction on optimal maps whenever the optimum is unchanged.

First realize $Z$ by \emph{all} places above $p$ in an algebraic
field $K$, unramified above $p$ and an auxiliary odd prime
$\ell\ne p$. In the tree of $Z$ use one quadratic step per level,
prescribing splitting for two children and inertia for one. Prescribe
also inertia at $\ell$, ensuring a genuine quadratic extension.
Every such place of the union still has group $\Z$ with the
corresponding rational prime of value one, since this is true at
each finite level. The earlier path argument applies. For this
inverse-limit topology on places compare Allcock and Vaaler
\cite[Section 2]{AllcockVaaler} in the Galois case.

Given a continuous $f:Y\to Z$, keep the identification of $Z$
already chosen and embed $Y$ as a closed binary sequence space. Write $\Delta_n$ for the clopen subset of
$Z\times\{0,1\}^n$ consisting of $(z,w)$ for which some $y\in Y$
has prefix $w$ and $f(y)$ agrees with $z$ through its first $n$ bits.
Construct a tower $K=L_0\subset L_1\subset\cdots$ of totally real
quadratic extensions. Keep a discrete place over $\ell$ at each
level. The admissible $p$-places at level $n$ will all have
$\nu(p)=1$ in group $\Z$. Identify their space with a clopen
subset of $Z\times\{0,1\}^n$ containing $\Delta_n$, starting
with all of $Z$. The first coordinate records restriction to $K$.

Split the places in $\Delta_n$ and ramify all other admissible
$p$-places, together with the chosen place over $\ell$. These
simultaneous instructions are possible even over $L_n$. Indeed,
by compactness the partition of the admissible places depends on
just finitely many membership tests in the valuation rings.
Choose a number subfield containing the test elements and a
uniformizer at the chosen place over $\ell$. Work there by the
Chinese remainder theorem as before, prescribing residue one
for splitting and valuation one for ramification. The prescribed
valuations remain one in $L_n$, by the choice of uniformizers.
The same trace determinant argument applies to any discrete
valuation ring here. Under ramification the group becomes
$\frac12\Z$ in the old normalization, since in $x+y\sqrt a$ the two
terms have distinct value parities after doubling. In particular
the auxiliary place stays discrete, and the ramified $p$-places
fail the test permanently.

The next admissible space is therefore $\Delta_n\times\{0,1\}$.
Record the last bit by the residue sign of the square root.
This gives a continuous bijection and hence a homeomorphism,
and the image contains $\Delta_{n+1}$. In the union $L$, the
admissible places correspond exactly to the pairs $(z,y)$
with $z=f(y)$. Indeed, a coherent chain of valuation rings gives
a valuation ring by union, admissibility is detected at finite
levels, and agreement of all finite prefixes cuts out precisely
the closed graph of $f$. The identification is a homeomorphism
by compactness and continuity of the finite tests. Since both spaces are nonempty and other primes are excluded
by the rational subgraph, both optima are $2p/(p-1)$. Projection to $Z$ gives
the required restriction.
\end{proof}

For instance with $E=\{11\}$ and $Y_{11}$ a Cantor space, there
are continuum many optimal maps up to isometry, each rigid for its
winding. Taking three distinct reductions with coefficients one gives
a winding with minimum parameter $11/4$. Now there are continuum
many normalized maps even \emph{with the winding fixed}, in a polytope
of dimension $11^2-1=120$.

\subsection{Global fields}
We prove the first row of Theorem~\ref{curves}. For number fields
only realization remains. Start over $\Q$ and repeat $n-1$ times
the quadratic step splitting just one prime over $p$ and prescribing
inertia at all others above $p$. The resulting field has exactly $n$
primes over $p$, all unramified. Use $d$ as above for $E=\{p\}$.
For rank three choose $c$ in the last field, totally positive and
with $-c$ nonsquare at all these primes, by the same approximation.
In either rank the number of marked primes above $p$ is $n$.

Over a global function field the characteristic must be $p$,
by Theorem~\ref{main}. The trivial valuation fails \eqref{avoid}
in rank at least two. All other valuation rings are local rings
at closed points of the regular projective curve by properness
and discreteness \cite[Tags 0BY1, 0BX5]{Stacks}. The test
\eqref{oddtest} applies verbatim and excludes rank greater than
three. Only finitely many places can pass, and they give distinct
signs as before, using a function vanishing at one and a unit at
another. Such a function exists by the Chinese remainder theorem
on an affine open containing the two points.

Over $\F_p(t)$ take $d$ a product of $n$ distinct monic irreducibles
of even degree. Take transverse coefficients $d$ or $d,cd$, with
$c\in\F_p[t]$ chosen by the Chinese remainder theorem so that
$-c$ is nonsquare at each factor. Exactly these $n$ places pass,
since $d$ has even order at infinity. Nonbipartiteness is automatic
by repeating a step $p$ times.

% degree.tex
\section{Rank and transcendence degree}\label{ranksec}

Call a valuation $\nu$ of residue characteristic $p\ge5$
\emph{admissible} if it satisfies \eqref{avoid}. We identify
valuations with their rings. Write $\Gamma=\nu(K^*)$. We first
give a dimension bound measuring how many different parities of
values a reduction needs.

\begin{thm}\label{degree}
Let $K$ have finite transcendence degree $t$ over its prime field.
Suppose $\nu$ is admissible. In characteristic zero assume also
that the multiples of $\nu(p)$ are cofinal in $\Gamma$. Set
\[
 l=\begin{cases}
 t & \chr K=p,\\
 t+1 & \chr K=0,
 \end{cases}
 \qquad g=\dim_{\F_2}\Gamma/2\Gamma.
\]
Then $g\le l$ and
\begin{equation}\label{refined}
 \rank q\le 1+2^{l+1}-2^{l+1-g}\le 2^{l+1}-1.
\end{equation}
Over rational function fields over the prime field the first bound
is attained with
$\cc=2p/(p-1)$ for every $0\le g\le l$ in characteristic $p$
and every $1\le g\le l$ in characteristic zero.

Suppose also that the graph is nonbipartite. In the top two ranks,
$\rank q>2^{l+1}-3$, the reduction induced by $\nu$ determines
$\nu$ uniquely. In characteristic $p$ and these ranks the
constructible space of admissible valuations is homeomorphic to
the space of reductions.
\end{thm}

We include the field-theoretic estimates for clarity. First, for any
valuation as in the theorem, with residue field $k$, we have
\begin{equation}\label{degreeineq}
 \operatorname{trdeg}_{\F_p} k+\dim_\Q(\Gamma\otimes\Q)\le l .
\end{equation}
Indeed lift algebraically independent residues and take elements
with rationally independent values, in characteristic zero requiring
independence modulo the rational span of $\nu(p)$. Together they
are algebraically independent. In a putative relation group by
the exponents of the latter elements. The nonzero polynomial
coefficients in the lifted residues have value zero in characteristic
$p$ and an integral multiple of $\nu(p)$ in characteristic zero,
by first dividing out the common power of $p$. Hence the groups
of terms have distinct values. This proves \eqref{degreeineq}, the
elementary form of the Abhyankar inequality used here. Independence
modulo $2\Gamma$ implies rational independence by removing common
powers of two from any integral relation. In particular $g\le l$.

Second, over a field of transcendence degree $s$ over $\F_p$, a
system of $m$ homogeneous quadratics in more than $2^{s+1}m$
variables has a common nonzero solution. Here is the quadratic
case of the Tsen--Lang argument \cite{Lang}. Over $\F_p$ sum
$\prod_j(1-f_j^{p-1})$ over all tuples, where $f_j$ are the
quadratics. The sum vanishes in $\F_p$ since each monomial has
some exponent less than $p-1$. This counts the solutions modulo
$p$, including zero. A bound $Cm$ persists under finite field
extensions by expanding in a basis, multiplying both counts by
the degree. Hence it persists under arbitrary algebraic extensions,
by restricting to the coefficients. Adjoining one variable doubles
$C$. Clear denominators, bound the coefficient degrees by $b$, and
seek polynomial solutions of degree less than $n$. There are $n$
unknowns per variable and at most $2n+b$ scalar equations per
quadratic. Take $n$ sufficiently large.

\begin{proof}[Proof of Theorem~\ref{degree}]
We prove that a nonsingular diagonal transverse subform $D$
has dimension at most $2^{l+1}(1-2^{-g})$. This suffices by
successively splitting off nonsingular lines. A trivial valuation
forces $D$ empty. For the induction suppose $D$ is nonempty,
and rescale its coordinates so all coefficients have positive
value, replacing a coefficient by its inverse if necessary.

We need a coarsening $w$ in which errors can be made smaller
than the coefficients by taking powers. Let $b$ be the largest
of their $\nu$-values. Quotient $\Gamma$ by the convex subgroup
\[
 H=\{\gamma:n|\gamma|\le b\ \text{for all }n\ge1\}.
\]
This is a subgroup by using $2n$ for the two summands.
The coarsening is nontrivial, still of residue characteristic
$p$ by cofinality in the mixed case. For $w(z)>0$, some power of
$z$ has $\nu$-value greater than $b$, so multiplying by $z$ once
more gives $w$-value strictly greater than the image of $b$.

Let $k$ be the residue field of $w$, of transcendence degree $s$,
and $\nu'$ its induced valuation with group $H$. Explicitly, give
a nonzero residue the $\nu$-value of any lift of $w$-value zero.
Let $a$ be the parity dimension for $w$. Then $s<l$ and $s+a\le l$
by \eqref{degreeineq} applied to $w$. The parity dimension for
$\nu'$ is $g-a$, since $H\cap2\Gamma=2H$.

Group the coefficients by their $w$-values modulo doubles.
Rescaling individual variables gives blocks $\lambda U$ with
$w$-unit coefficients in $U$. Take $\lambda=1$ in the zero
class and one of the original coefficients otherwise.
In the zero class the residue form represents no $\nu'$-unit,
since lifting the coordinates of such a representation gives a
$\nu$-unit.
By induction this block has dimension at most
$2^{s+1}(1-2^{-(g-a)})$.

For any other class the residue form of $U$ is anisotropic.
Otherwise lift a nontrivial zero to $z$ and correct one unit
coordinate with target $U(z)=\lambda$. The corresponding
partial derivative is a $w$-unit, so subtracting the error divided
by this derivative preserves that unit coordinate and at least
doubles the value of the error. By our choice of $w$ we reach
$w(U(z)-\lambda)>w(\lambda)$. Now $\lambda U(z/\lambda)$
is congruent to one modulo the maximal ideal of $w$, hence is
a $\nu$-unit. This contradiction bounds each such block by
$2^{s+1}$. Summing gives
\[
 \dim D\le 2^{s+1}\bigl(2^a-1+1-2^{-(g-a)}\bigr)
        =2^{s+a+1}(1-2^{-g}),
\]
as required.

In the top two ranks \eqref{refined} forces $g=l$. By
\eqref{degreeineq} the residue field is algebraic over $\F_p$,
so there is no proper refinement. This argument applies also to
the canonical coarsening, which preserves cofinality in characteristic
zero. Theorem~\ref{canonical} proves uniqueness. In characteristic
$p$ the last assertion follows by compactness and Hausdorffness,
as in Corollary~\ref{components}.

For sharpness let $K$ be rational in $t$ variables over its prime
field. Write $Z_1,\ldots,Z_l$ for those variables, prepending
$d=p$ or $3p$ with $d\equiv3\pmod4$ in characteristic zero.
Give the first $g$ entries the successive basis values in
lexicographically ordered $\Z^g$, with $g\ge1$ required in
characteristic zero. Concretely in characteristic zero take the
minimum $p$-adic order of the polynomial coefficients, then on
the residue take the orders in the first $g-1$ variables in turn.
In characteristic $p$ just take the successive variable orders.
These give valuations by multiplication of leading coefficients.
The residue field is $\F_p(Z_{g+1},\ldots,Z_l)$.

Choose $c$ a positive integer with $-c$ nonsquare modulo $p$.
Take $q=X^2+D$ with
\[
 D=\mathop{\perp}_{I\subseteq\{1,\dots,l\},\
           I\cap\{1,\dots,g\}\ne\varnothing}
       \left(\prod_{i\in I} Z_i\right)\ang{1,c}.
\]
Each nonzero parity block has anisotropic residue form, as is
seen by continuing the valuation through the remaining variables.
There the monomials have distinct parities and the binary forms
reduce to anisotropic planes. Thus in each block the least
value of a nonzero summand cannot be cancelled, and different blocks cannot cancel. This
proves admissibility. The coefficients give the asserted rank.
In characteristic $p$ a step repeated $p$ times forces the claimed
optimum. In characteristic zero the rational binary subgraph
$X^2+dY^2$ does so, by Section~\ref{examples}.
\end{proof}

Cofinality matters. Over $\Q(T)$, first take order at $T=0$ and
then $p$-adic order on the residue field $\Q$. For $d$ as above,
\[
 X^2+dY^2+T\sum_{i=1}^m Z_i^2
\]
has this admissible valuation for every $m$. The sum of squares
is anisotropic over $\Q$, so the last block has odd $T$-order
whenever nonzero. At $T$-order zero the transverse residue has
odd $p$-adic order. Here $\nu(T)>n\nu(p)$ for every $n$.

% surface.tex
\section{Isolated optimal maps over function fields}\label{surface}

We prove the last two rows of Theorem~\ref{curves}. More generally
fix $p\ge5$ and consider $X_p$ for a nonbipartite form of rank
at least two over a field $K$ as in these rows. We may suppose
that $K$ has characteristic zero or $p$. We need two pieces of information about a valuation giving
a reduction. Where does it have its centre, and when does the
reduction remember the valuation?

In the constructible topology the space of extensions of a
nontrivial valuation to a transcendental extension has no isolated points
\cite[Theorem 8.2 and Corollary 8.5]{Spirito}. Here we must impose
admissibility and then identify valuations with the same reduction.

First suppose the rank is finite. Write $q=X^2+D$, discarding the
radical, with $D=\sum_i d_i Y_i^2$ diagonal and nonsingular.
We use the classical decomposition into residue forms by parity of
values, cf.\ Springer \cite{Springer}. For the use of such decompositions
on regular models see especially Becher, Grimm and Gupta
\cite[Lemmas 2.2--2.3 and Proposition 4.1]{BGG}, on isotropy over
completions. The unit avoidance problem requires keeping track also
of valuations of rank two.

\subsection{Local rules}
Choose an integral regular proper surface $\mathcal X$ with function field
$K$, over $\Z_{(p)}$ in characteristic zero and over $\F_p$
otherwise. We require that the union of the supports of the divisors
of all $d_i$, together with the special fibre in characteristic
zero, have strict normal crossings. Call this union the boundary
and call a boundary component \emph{vertical} if its function
field has characteristic $p$. Thus in equal characteristic all
boundary components are vertical.

Here are the geometric inputs. In characteristic zero take the
closure over $\Z_{(p)}$ of a projective curve over $\Q$ with
function field $K$. In characteristic $p$ start with a projective
model over $\F_p$. The resulting integral surface is excellent.
Thus normalization is finite. The normal surface has only finitely
many singular points and its normal local rings have normal
completions. Apply Lipman's resolution of surfaces, then embedded
resolution of the boundary by blowups at closed points
\cite[Tags 0BGP, 0BI4, 0BIC]{Stacks}. The finiteness of normalization
for each boundary curve follows again from excellence.
We may later include finitely many further rational functions by
such blowups. An admissible valuation dominates the local ring
of a unique point of $\mathcal X$, its \emph{centre}, by properness
\cite[Tag 0BX5]{Stacks}. It lies on the boundary since otherwise
the $d_i$ are units. It is the generic point of a vertical
component or a closed point over $p$.

At a closed point $z$ over $p$ choose regular parameters $x,y$
in the local ring $R$ so that the divisor is supported on $xy=0$.
Write $k$ for the finite residue field. Up to rescaling individual
coordinates by elements of $K^*$ we have
\[
 D=\mathop{\perp}_{a,b\in\{0,1\}} x^a y^b U_{ab},
\]
where each $U_{ab}$ has diagonal unit coefficients in $R$.
Call $z$ \emph{good} if $U_{00}$ is empty and all the residue
forms $\bar U_{ab}$ over $k$ are anisotropic. Empty forms count
as anisotropic. The test is unchanged by multiplying the parameters
by units or interchanging them. If there is only one branch of
the divisor through $z$, only the parity on that branch is needed.

\begin{lem}\label{good}
At a good point, every $s>0$ gives an admissible monomial valuation,
ordering $x^iy^j$ by $(is+j,i)$ lexicographically. Different
weights give different reductions.
\end{lem}
\begin{proof}
Here is a construction that also works for the lexicographic
order below. Totally order $\Z^2$ additively with both basis
vectors positive. Let $I$ be the $R$-span of $x^iy^j$ for positive
pairs $(i,j)$. It is an ideal of $R+I$, containing $x$ and $y$.
If $1\in I$, clearing denominators gives
\[
 x^my^n=x^{m+1}a+y^{n+1}b,\qquad a,b\in R,\quad m,n\ge0,
\]
since each positive pair has a positive coordinate. For $m>0$,
primality of $x$ gives $x\mid b$, reducing $m$ by one.
At $m=0$ we get $x\mid 1-yb$, impossible. Thus $I$ is proper
and $(R+I)/I=k$. By \cite[Lemma 9]{Core} a valuation dominates
$(R+I)_I$, so it orders the monomials as prescribed.

In fact every nonzero element of $R$ is a finite sum of distinct
monomials times units. Remove the common power of $x$. Modulo $x$
the remainder has some order $n$ in the discrete valuation ring
$R/(x)$. For $n=0$ it is a unit. Otherwise subtract a lift of
its image modulo $y$, either zero or a positive power of $x$
times a unit, using $R/(y)$. Divide by $y$ and repeat with $n-1$.
The resulting terms have distinct $y$-exponents. Hence the least
term determines the value, even on passing to quotients, and
equal values mean equal leading exponents. This proves uniqueness
and gives residue field $k$. The value group is the ordered
exponent lattice itself, isomorphic to $\Z s+\Z$ for irrational $s$.

In a nonzero block the value is $(a,b)$ plus twice the least value
of a coordinate, by dividing by such a coordinate and reducing.
Different blocks have different parities in the value group, none
zero modulo twice the group. Thus $D$ represents no unit.
For a fixed coefficient of parity $(a,b)$ and its multiples by
$x^{2i}y^{2j}$, the signs in \eqref{stereo} are those of
$(a+2i)s+b+2j$ away from equality. Given $0<s<t$, take $i$
so large that $(a+2i)(t-s)>2$ and choose $j\in\Z$ so the expression
is negative at $s$ and positive at $t$.
\end{proof}

We use the following elementary lifting observation. A diagonal
unit form over a local ring with $2$ invertible and isotropic residue
form represents any target in the maximal ideal modulo any prescribed
power of that ideal. Start at a nonzero residue zero. Correct a unit
coordinate as in \cite[Lemma 17]{Core}, dividing the error by a unit
derivative. Each correction at least doubles the exponent of the
error ideal.

\begin{lem}\label{flags}
If an admissible valuation centred at $z$ fails the good-point
test, then after possibly exchanging $x,y$ it is the flag valuation
\[
 \nu(f)=\bigl(m,\ \operatorname{ord}_y(\overline{x^{-m}f})\bigr),
 \qquad m=\operatorname{ord}_x f,
\]
with lexicographic order. Here the bar denotes residue along the
curve $C$ given locally by $x=0$. Put
\[
 E_a=(U_{a0}\bmod x)\perp y(U_{a1}\bmod x)
 \qquad(a=0,1)
\]
over its function field $\kappa(C)$. At any point this flag is
admissible if and only if $U_{00}$ is empty, $\bar U_{01}$ is anisotropic and
$E_1$ is anisotropic.
\end{lem}
\begin{proof}
$U_{00}$ must be empty. Suppose $\bar U_{ab}$ is isotropic.
Apply the lifting observation with target $x^a y^b$. If
$N\min(\nu(x),\nu(y))>a\nu(x)+b\nu(y)$ for some $N$, we obtain
a value of $U_{ab}$ of value $a\nu(x)+b\nu(y)$. Dividing its
input by $x^a y^b$ gives a unit represented by $D$, impossible.
Hence one parameter, say $x$, has value larger than every multiple
of the value of the other. This orders the monomials
lexicographically, forcing the stated flag by the uniqueness
argument of Lemma~\ref{good}.

The same argument with target $y$ excludes isotropy of
$\bar U_{01}$. If $E_1$ were isotropic, apply the observation in
$R_{(x)}$ to $U_{10}\perp yU_{11}$ with target $x$ modulo $x^2$.
Dividing the input by $x$ gives a value of $D$ congruent to one
modulo $x$ in that ring, a flag unit. Conversely $E_0=y(U_{01}\bmod x)$
is anisotropic with all nonzero values of odd $y$-order. If $E_1$
is also anisotropic, the two blocks have opposite $x$-order
parities, by the least-coordinate argument of Lemma~\ref{good}.
At $x$-order zero the residue therefore has odd $y$-order.
\end{proof}

\subsection{Isolation and approximation}
We claim that the isolated points of $X_p$ are precisely the
reductions given by admissible flags at points failing the
good-point test with $U_{01}$ nonempty, using the order of
parameters in Lemma~\ref{flags}. Each comes from a unique valuation.

Indeed, at such a flag there is a transverse value $d$ of least
positive value $(0,1)$. Every scalar $a$ outside its ring satisfies
$\nu(a^2d)<0$, so the ring is already the canonical one by
\eqref{cone}. It has no proper refinement, since its residue field
is finite. Explicitly any refinement contains the flag ideal, and
each flag unit has a positive power congruent to one modulo that
ideal, so remains a unit.

Use the compact constructible space and the continuous quotient
map of Corollary~\ref{components}. Having centre $z$ is open in the constructible topology. In an
affine neighbourhood require the generators of its coordinate ring
over the base to have nonnegative value and the generators of the
ideal of $z$ to have positive value. The complement has compact image,
which misses our reduction. Its open complement in $X_p$ has at
most two points by Lemma~\ref{flags}, proving isolation. These
flags occur only at crossings, since both $U_{01}$ and some
$U_{1b}$ are nonempty. There are finitely many crossings. Moreover
$\dim D\ge3$ since one of the $\bar U_{1b}$ is isotropic.

Conversely, consider a reduction not on the list, and fix finitely
many of its signs to be preserved. By \eqref{stereo} they are strict
sign conditions on values of nonzero $D(h)$, after discarding the constant signs. Indeed the
only steps missing from that parametrization have trace $-1$.

First we may replace any flag of Lemma~\ref{flags} with $U_{01}$
empty by the order along its first curve $C$. Indeed every nonzero
value of $D$ has odd order there, so the signs are unchanged.
The curve must be vertical by the odd-relation
argument in Theorem~\ref{canonical}.

A valuation centred at the generic point of a vertical component
is the order along it, by discreteness.
For such an admissible divisorial valuation all coefficients of
$D$ have odd order along that component. After removing squares
and a common uniformizer, the residue form over its function field
is anisotropic by the lifting observation, just as for $E_1$.
Changing the uniformizer only rescales this residue form by a
common factor, up to square changes of coordinates. By Hasse--Minkowski over this global function field
\cite[Theorem 1.1]{BGG} it remains anisotropic over the completion
at some closed point. Both $\bar U_{10}$ and $\bar U_{11}$ there
must be anisotropic, since an isotropic residue zero would lift in
the complete ring. The point is good.

We first finish the approximation in ranks two and three. In this
case there are no flags on the proposed list on \emph{any} model.
Resolve the finitely many tested functions as well. By the preceding
argument we have a good closed point, either as centre or on a
divisor giving our reduction. The tests are now monomials times
local units. In the first case the strict signs of the integral
linear expressions in $\nu(x),\nu(y)>0$ persist on a nonempty open
interval of real weight ratios. Indeed they impose strict rational
lower and upper bounds, and each lower bound is less than each
upper bound by cross multiplication in the ordered group. In the
second case, taking $x$ along the divisor and its weight sufficiently
large preserves all signs since the tested $x$-orders are nonzero.
Lemma~\ref{good} gives infinitely many distinct reductions with
those signs.

In higher rank one can read off \emph{all} the reductions on the
original model. At each good crossing take the ordered interval
$[0,\infty]$, splitting each positive rational into two consecutive
points. For $s=m/n$ in lowest terms these stand for the two orders
on monomials given by
\[
 (mi+nj,-i),\qquad (mi+nj,i)
\]
on the exponent pair $(i,j)$. At zero and infinity take $(j,i)$
and $(i,j)$, respectively. Elsewhere take $si+j$.

\begin{prop}\label{slopes}
Suppose $4\le\rank q<\infty$. The part of $X_p$ off the isolated
list is the quotient of these finitely many split intervals, with
their order topologies, by the following identifications.
\begin{enumerate}
\item At $s=m/n$ identify the two points if $ma+nb$ is odd for
every nonempty block $U_{ab}$.
\item Identify endpoints along the same boundary component
if all $d_i$ have odd order there. The endpoints $0,\infty$
correspond to $y=0,x=0$, respectively.
\end{enumerate}
For two valuations centred at the same good crossing, equality
of the reductions can be tested on just the signs of the orders of
$d_i x^{2j}y^{2k}$ for all $i$ and $j,k\in\Z$.
\end{prop}
\begin{proof}
A good point must be a crossing. Indeed at least three transverse
coefficients cannot all lie in one anisotropic block over a finite
field. Each interval maps continuously to $X_p$ by the construction
in Lemma~\ref{good}. A finite monomial expansion uses only finitely
many comparisons, each locally constant on the split interval.
The intervals are compact by order completeness. Every point is a
limit of points giving distinct reductions, by the separation in
Lemma~\ref{good}.

It remains to prove coverage and check the fibres. A divisorial
reduction has a good point as proved above and is given there by
the corresponding endpoint, since all transverse orders are odd.
At a good centre, if $\nu(x),\nu(y)$ are rationally independent,
they define one of our orders. Indeed the cut of rational numbers
$m/n$ for which $m\nu(y)<n\nu(x)$ determines all comparisons
except possibly at the cut itself, where the two tie rules suffice.

Otherwise let $\nu(x):\nu(y)=m:n$. Blow up the point. If $m<n$
the centre is in the direction with parameters $x,y/x$, of weights
$m,n-m$. This point is good, since the residue field is unchanged
and the parity change $(a,b)\mapsto(a+b,b)$ is invertible modulo two.
Proceed symmetrically for $n<m$. At equal weights blow up once more.
The centre is now on the exceptional curve away from the two
coordinate directions, since $y/x$ is a unit. Only one branch
passes through it. If closed it cannot be good, so the flag rule
gives the reduction of the exceptional divisor, just as at its
generic point. The two coordinate directions are good by the same
parity calculation. Their flags along the exceptional divisor give
that reduction. In the original parameters these flags are exactly
the two orders at $m/n$. Indeed the common first order has weights
$m,n$ by reversing the subtractions, and the ratio $x^n/y^m$
is a parameter at one of the two points of the exceptional curve
and has a simple pole at the other.

Finally an irrational order has no proper nontrivial coarsening.
For a lexicographic order the only such coarsening keeps the first
coordinate, since the infinitesimal copy of $\Z$ is the only proper
nonzero convex subgroup. This gives the divisor just described
(or the original component at an endpoint). It is admissible
exactly when all coefficient orders there are odd. A coefficient
of even order gives a unit after rescaling. With all orders odd, the flag
test gives anisotropy of $E_1$, hence avoidance along the divisor.
In this case the divisor is vertical by the odd relation.
At an interior rational the divisor has centre the original
crossing, whereas at an endpoint its centre is generic.
Theorem~\ref{canonical} and uniqueness of centres now give precisely
the stated identifications.

For the last assertion replace each valuation by its monomial
representative at the same crossing. Distinct slopes are separated
by the tests of Lemma~\ref{good}, including the one-sided limits
at the endpoints. At a tie where $ma+nb$ is even for an occupied
block, $(a,b)\equiv(n,-m)\pmod2$ since $(a,b)$ is nonzero
modulo two. Thus a test in that block has exponent $(n,-m)$
and separates the two orders.
\end{proof}

\begin{cor}\label{modeltest}
For a nonbipartite form of finite rank at least two, $X_p$ is
nonempty if and only if at least one of the following tests
succeeds on the original resolved model.
\begin{enumerate}
\item On some vertical component all $d_i$ have odd order and
the residue form after removing squares and a common uniformizer
is anisotropic over the function field of the component.
\item Some crossing over $p$ is good.
\item At a crossing over $p$ failing the good-point test, some
ordering of the parameters passes the flag test of
Lemma~\ref{flags} with $U_{01}$ nonempty.
\end{enumerate}
The first two tests together detect precisely the existence of an
accumulation point. The successful ordered crossings in the third
test count the isolated points.
\end{cor}
\begin{proof}
By the preceding argument the only case to check is a good point
away from crossings. All $d_i$ then have odd order on the unique
boundary component through it. Anisotropy after reduction at the
point implies anisotropy on that component, by dividing a putative
zero by a coordinate of least order. Conversely the first test
gives admissibility by the same least-coordinate argument along
the component.
\end{proof}

Thus only finitely many anisotropy tests over finite and global
fields are needed on a given model. An odd relation bounds the
candidate primes in advance by its length.

Since $K$ is countable, $X_p$ is metrizable. Removing its finitely
many isolated points leaves either the empty set or a nonempty
compact perfect zero-dimensional metrizable space, hence a Cantor
space by Brouwer's characterization. At a good point each of the three nonzero parity
classes has dimension at most two over the finite residue field,
so accumulation requires $\rank q\le7$. In characteristic $p$ the
same bound holds for all reductions by Theorem~\ref{degree}.

The size of the radical is irrelevant. In infinite
rank take the span of $e$, an odd relation and seven mutually
orthogonal nonsingular vectors in $e^\perp$. Such vectors exist
by successive orthogonal splitting. The restriction has rank at
least eight, so its admissible valuation rings are finite in
number by isolation and uniqueness, and absent in characteristic $p$. Every ring admissible for the
full form is among them. This gives the upper bounds in
Theorem~\ref{curves}.

In characteristic zero the bound seven concerns accumulation. For
comparison, the $u$-invariant of a function field of a curve over a
non-dyadic $p$-adic field is eight \cite{PS}. In our setting a
single flag can support arbitrarily large rank.

\subsection{Realizations in characteristic zero}
Work over $\Q(T)$, with $T$ any fixed positive
transcendental real number. Begin with $X^2+dY^2$ as in
Theorem~\ref{universality}. This section of the form ensures
nonbipartiteness and excludes reductions at every other prime
$\ge5$. We will use one rational root per isolated point. The
roots need not be distinct modulo $p$.

Put $r_i=1-ip$ and $F=\prod_{i=1}^n(T-r_i)$, allowing $F=1$
when $n=0$. Write $f=bF$ and $H=p-1+uF$.
\begin{itemize}
\item For $F_n$, $n\ge1$, put $b=u=1$. Adjoin the coefficients
$f,fH$ and as many further copies of $f$ as desired, possibly
infinitely many.
\item For $\mathcal C\sqcup F_n$, $n\ge0$, put $b=T$ and $u=T+a$.
Choose a positive integer $c$ with $-c$ nonsquare modulo $p$
and $-c\not\equiv 1+(-1)^n\pmod p$. At least two nonsquares
are available. Choose $a>0$ integral with
$a(-1)^n\equiv 1+c\pmod p$. Thus $H(0)\equiv c$ and
$a\not\equiv-1$ modulo $p$. Adjoin the first
$\rank q-2$ coefficients of the list
\[
 f,\quad fH,\quad df,\quad cdf,\quad cd .
\]
\end{itemize}
In both cases we take rank at least four. All coefficients
are positive since the chosen roots are negative.

Let $\nu$ be admissible over $p$. We must have $\nu(T)\ge0$,
since otherwise $H/f$ is a unit represented by the $fH$ term.
Also $f$ cannot be a unit. If $\nu(F)>0$, then $b,u$ are units.
We claim that $\nu(F)>N\nu(p)$ for every $N$. Otherwise choose
an integer $h$ with $\nu(h^2+p-1)>\nu(F)$ by lifting $1$ modulo
$p$ to a sufficiently high power of $p$. The two terms $f,fH$
at coordinates $h/f,1/f$ then give the unit
\[
 \frac{h^2+H}{f}=\frac{u}{b}+\frac{h^2+p-1}{f},
\]
a contradiction.

Consequently one $T-r_i$ has value larger than every multiple of
$\nu(p)$. This forces the flag given by order at $r_i$ followed
by $p$-adic order on $\Q$, as is seen by expanding polynomials
in $T-r_i$. Conversely each such flag works. Among transverse
coefficients of order one at $r_i$, division by $f$ gives positive
rational residues, since $H(r_i)=p-1$. Their residue form is
anisotropic. The remaining block is $d\ang{1}$ or $d\ang{1,c}$,
whose nonzero values on the residue field have odd $p$-adic order.
The two blocks have opposite order parities at $r_i$, so the same
least-term argument as in Lemma~\ref{flags} applies. This includes
infinite rank since each vector has finite support. Each flag
is the unique valuation giving its reduction, by the least positive
value of $d$ and finiteness of the residue field as above.
It is isolated, since $\nu(F)>0$ selects just these finitely
many valuations and the complementary compact set misses
their reductions.

The only remaining possibility is the second construction with
$\nu(T)>0$. At $T=p=0$ on the projective line over $\Z_{(p)}$
the boundary has normal crossings and the point is good.
Indeed all pairs within a parity class have ratio $c$ modulo $p$
in the given order. Resolution away
from this point leaves it unchanged. The approximation argument
there gives a nonempty Cantor part with no further isolated points.
Finally the starting binary form and its extension by $T$ alone
have this same good point, giving ranks two and three.

\subsection{Realizations in characteristic \texorpdfstring{$p$}{p}}
Work over $\F_p(s,t)$. Here the issue is to make the first
residue form of a flag anisotropic over a global function field
even though a residue block splits at the specified point.
We use an auxiliary rational point on the same curve.

Let $N_1,\ldots,N_l\in\F_p[t]$ be distinct monic irreducibles
of even degree, $l\ge1$. For instance, take degrees $2,4,\ldots,2l$.
Put
\[
 M=\prod_i N_i,\qquad d=\lambda M,
 \qquad \lambda\in\F_p^\times,\quad -d(0)\ \text{nonsquare}.
\]
Such a scalar exists since $M(0)\ne0$. Choose $H,J\in\F_p[t]$
with $H\equiv J\equiv t\bmod t^2$. Modulo each $N_i$ require
$-J$ nonsquare and prescribe $-H$ to be $1$ or a nonsquare,
independently at each point. The Chinese remainder theorem
gives all these conditions simultaneously.

In ranks four through seven take the first $\rank q-1$
transverse coefficients in
\[
 d,\quad s,\quad s(s+H),\quad ds,\quad dsJ,\quad dJ.
\]
Every admissible valuation is centred at one of the $l$ points
$s=N_i(t)=0$ on the affine plane. Indeed $t$ cannot have a pole,
since $d/t^{\deg M}$ would be a represented unit. Hence $s$ has
no pole either, since then $(s+H)/s$ would be a represented unit.
Now both $s$ and $d$ must have positive order.

At each intersection put $x=s,y=d$. The blocks $U_{01},U_{10},U_{11}$
are initial parts of $\ang{1,J},\ang{1,s+H},\ang{1,J}$, respectively.
Thus we have a good point if $-H$ is nonsquare. Otherwise we have
exactly one admissible flag. The reverse order is excluded by the
split binary block. For the stated order $E_1$ is an initial part
of $\ang{1,H,d,dJ}$ over $\F_p(t)$. At the auxiliary point
$t=0$ the even terms are $1,d$ and the odd terms are $H,dJ$,
up to truncation. Dividing the latter by $t$, we obtain in
each case a subform of $\ang{1,d(0)}$ on reduction. This proves
anisotropy over $\F_p(t)$. There is
already a normal crossing at each of these points, so resolution
elsewhere cannot add any admissible centres.

Taking $n$ points of the second type alone gives $F_n$. Taking
$m$ of that type and one good point gives $\mathcal C\sqcup F_m$.
In ranks two and three use just $d$ or $d,s$, with $l=1$.
The intersection is good in both cases. This finishes the proof
of Theorem~\ref{curves}.

% credits.tex
\section*{Methodology and AI disclosure}
This manuscript continues the A-052 notes of the \emph{Six Chromatic
Plane} project. The project records identify the AI system used
for the earlier investigation as GPT-6.3 Astra Persistent. Those
notes provided the underlying classification and proof drafts.
OpenAI Codex, based on GPT-6, generated the text and contributed
mathematical arguments, including the analysis of the polytope for
a prescribed winding and the description by orders of monomials.
It searched the literature, checked proofs, ran examples and developed
the accompanying Lean~4 formalization. The formalization verifies
the central winding and topology arguments and explicit families.
Its abstract surface results use hypotheses for the geometric and
local-global inputs. The verification report specifies the scope.
Independent human review is pending.

% Bibliography
\makeatletter\renewcommand{\@biblabel}[1]{#1.}\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}